\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Total-momentum resource frontiers for negative null energy},pdfauthor={Lin Tao}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\Om}{\Omega}
\newcommand{\bb}{\mathfrak b}
\newcommand{\Ql}{Q_h}
\newcommand{\Qs}{Q_{h,\eta}}
\newcommand{\Iab}{\mathcal I(A,B)}
\newcommand{\ER}{\mathbf1_{[0,R]}(L)}
\title{Total-momentum resource frontiers for negative null energy}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\
\texttt{teller.lin@outlook.com}\\
\href{https://orcid.org/0009-0004-1291-515X}{ORCID: 0009-0004-1291-515X}}
\date{16 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For the four-dimensional free massless minimally coupled real scalar field,
we determine which separate budgets on total invariant mass and total
transverse momentum control compactly sampled energy on a true null line.
With a hard cap on the actual total \(L=P\cdot k\), put
\(X=P^2/m_*^2\) and \(T=|P_\perp|^2/t_*^2\). For arbitrary finite,
continuous, nonnegative, nondecreasing gauges \(A,B\) vanishing at zero,
the constraints \(\langle A(X)\rangle\le C_A\) and
\(\langle B(T)\rangle\le C_B\), with positive budgets, give a uniform lower
bound exactly when
\(\int_0^\infty\int_0^\infty[1+A(x)+B(y)]^{-1}\,dx\,dy<\infty\).
The result includes a sharp power/logarithm tradeoff and requires no doubling
condition or mixed product moment. We give all-sector estimates and smooth
vacuum--two-particle counterexamples, retaining the original positive
number term. We also prove directly the transverse-moment threshold
\(p>2\) under literal hard caps on \(L\) and \(P^2\).
In a different resource class, a null-line counterexample preserves one
exact joint law of \((L,P^2)\) and fixed sector weights. For a fixed
transverse null sheet without opposite-null averaging, the soft budget
\(\langle L^2(1+X)^\nu\rangle\le C\) gives a lower bound exactly for
\(\nu>1\). The observables, resource classes, and cutoff quantifiers are
kept separate throughout.
\end{abstract}

\section{Model, observables, and resources}

The field is the real massless minimally coupled free scalar in Minkowski
space with signature \((+---)\), in its standard bosonic Fock
representation. We set \(c=\hbar=1\), fix
\(k=(1,0,0,1)\), and use vacuum normal ordering. Thus the null stress is
\(:T_{kk}:=:(k\cdot\partial\phi)^2:\).
Let \(g\in C_c^\infty(\mathbb R;\mathbb R)\) be nonzero and put \(h=g^2\).
The true null-line observable is
\begin{equation}
 \Ql=\int_{\mathbb R}h(\lambda)
 :(k\cdot\partial\phi)^2:(\lambda k)\,d\lambda .
 \label{eq:line}
\end{equation}
Later we use a different observable, the fixed transverse null sheet
\begin{equation}
 \Qs=\int_{\mathbb R}\int_{\mathbb R^2}
 h(\lambda)\eta(y)
 :(k\cdot\partial\phi)^2:(\lambda k+y)\,d^2y\,d\lambda ,
 \label{eq:sheet}
\end{equation}
where \(y=(0,y_1,y_2,0)\) and
\(\eta\in C_c^\infty(\mathbb R^2)\) is nonnegative and nonzero.
The profile \(\eta\) is fixed. Neither observable is averaged in the
opposite null direction.

All state classes consist of positive trace-one Fock-normal density
matrices with Hadamard two-point functions. Expectations of
\eqref{eq:line} and \eqref{eq:sheet} are defined by differentiating the
smooth difference of the state and vacuum two-point functions and
restricting that difference to the indicated sampling set.
We do not pull the singular unsubtracted vacuum distribution back to a
null line. Operator calculations below first use spatial mollification.

Let \(P=d\Gamma(p)\) be the actual total translation generator and fix
scales \(m_*,t_*>0\). The strongly commuting nonnegative resources are
\begin{equation}
 L=P\cdot k,\qquad X=\frac{P^2}{m_*^2},\qquad
 T=\frac{|P_\perp|^2}{t_*^2}.
 \label{eq:resources}
\end{equation}
Here \(P^2\) is the square of the total four-momentum, and
\(|P_\perp|^2\) is the square of the transverse sum. They are not sums of
one-particle squares. The transverse frame and \(k\) are fixed;
in particular, the transverse resource is not invariant under the full
Lorentz group. No laboratory-Hamiltonian or particle-number budget is
assumed.

The main theorem concerns two separate expectation budgets.
Separate budgets assert neither statistical independence nor a prescribed
joint probability law. The exact-law obstruction in
Section~\ref{sec:law} is a separate theorem. Table~\ref{tab:classes}
summarizes the classes so that neither the sampler nor the resource is
silently changed.
\begin{table}[ht]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{.15\textwidth}X p{.26\textwidth}@{}}
\toprule
Sampler & Actual total-resource condition & Lower-bound criterion\\
\midrule
Null line & \(L\le R\), \(\langle A(X)\rangle\le C_A\),
 \(\langle B(T)\rangle\le C_B\) & \(\Iab<\infty\)\\
Null line & \(L\le R,\ X\le\Xi\), \(\langle T^{p/2}\rangle\le C_T\)
 & \(p>2\), for \(p>0\)\\
Null line & One fixed full law of \((L,X)\) and fixed vacuum/two-particle weights
 & An unbounded sequence exists\\
Fixed sheet & \(\langle L^2(1+X)^\nu\rangle\le C\), no hard cap
 & \(\nu>1\), for \(\nu\ge0\)\\
\bottomrule
\end{tabularx}
\caption{All budgets and hard-cap constants in the corresponding
theorems are strictly positive. The exact-law row is existential in the
common law, not a claim for every prescribed law.}
\label{tab:classes}
\end{table}

\section{Exact kernels, geometry, and regulated forms}
\label{sec:tools}

\subsection{Raw pair functional and the positive number term}
Use the invariant measure and field normalization
\begin{equation}
 d\mu(p)=\frac{d^3\mathbf p}{(2\pi)^3\,2|\mathbf p|},\qquad
 \phi(x)=\int d\mu(p)
 \bigl(a(p)e^{-ip\cdot x}+a^\dagger(p)e^{ip\cdot x}\bigr),
 \label{eq:field}
\end{equation}
with the CCR delta function relative to \(d\mu\).
A symmetric \(n\)-particle wavefunction has squared norm
\(\int|\psi_n|^2d\mu^n\), and
\(\widehat h(\omega)=\int h(\lambda)e^{-i\omega\lambda}\,d\lambda\).
Writing \(r=p\cdot k,\ s=q\cdot k\), direct differentiation gives
\begin{align}
 \bb_0(p,q)&=-rs\,\widehat h(r+s),&
 A_h(p,q)&=2rs\,\widehat h(s-r),\label{eq:line-kernels}\\
 \Ql&=d\Gamma(A_h)+\mathcal C+\mathcal C^*,&
 \mathcal C&=\int\bb_0(p,q)a(p)a(q)\,d\mu(p)d\mu(q).
 \label{eq:normal-form}
\end{align}
In particular,
\begin{equation}
 \langle f,A_h f\rangle
 =2\int h(\lambda)\left|
 \int r e^{-ir\lambda}f(p)\,d\mu(p)\right|^2d\lambda\ge0.
 \label{eq:number-gram}
\end{equation}
The raw vacuum-to-two-particle functional and the reduced upper-bound
kernel are different:
\begin{equation}
 \ell(f)=\langle\Om,\Ql f\rangle
 =\int\bb(p,q)f(p,q)\,d\mu(p)d\mu(q),\qquad
 \bb=\sqrt2\,\bb_0,\qquad K=\frac{\bb_0}{\sqrt{rs}}.
 \label{eq:raw}
\end{equation}
This fixes both the \(\sqrt2\) normalization and the complex phase of
every counterexample below.

\subsection{Pair geometry with the spectator retained}
For \(p=(p^0,v,p^3)\), put \(r=p^0-p^3>0\) and \(v=p_\perp\).
Then
\begin{equation}
 p^0=\frac12\left(r+\frac{|v|^2}{r}\right),\quad
 p^3=\frac12\left(\frac{|v|^2}{r}-r\right),\quad
 d\mu(p)=c_\mu\frac{dr\,d^2v}{r},\quad
 c_\mu=\frac1{2(2\pi)^3}.
 \label{eq:null-coords}
\end{equation}
The omitted \(r=0\) ray has zero mass-shell measure.
For \(q=(s,w)\), introduce
\begin{equation}
 t=r+s,\quad u=v+w,\quad d=v/r-w/s,\quad
 x=\frac{rs|d|^2}{m_*^2},\quad y=\frac{|u|^2}{t_*^2}.
 \label{eq:pair-coords}
\end{equation}
The exact inverse and Jacobian are
\begin{align}
 v&=\frac r t u+\frac{rs}{t}d,&
 w&=\frac s t u-\frac{rs}{t}d,\nonumber\\
 (p+q)^2&=rs|d|^2,&
 d^2v\,d^2w&=\left(\frac{rs}{t}\right)^2d^2u\,d^2d.
 \label{eq:jac}
\end{align}
Consequently
\begin{align}
 |K|^2d\mu(p)d\mu(q)
 &=c_\mu^2\frac{(rs)^2}{t^2}|\widehat h(t)|^2
 dr\,ds\,d^2u\,d^2d,\label{eq:reduced-measure}\\
 |\bb|^2d\mu(p)d\mu(q)
 &=2c_\mu^2\frac{(rs)^3}{t^2}|\widehat h(t)|^2
 dr\,ds\,d^2u\,d^2d.\label{eq:raw-measure}
\end{align}
After the two angular integrations, the last measure, when multiplied
by a function of \(r,s,x,y\), becomes
\begin{equation}
 2\pi^2 c_\mu^2m_*^2t_*^2
 \frac{(rs)^2}{t^2}|\widehat h(t)|^2\,dr\,ds\,dx\,dy .
 \label{eq:raw-angular}
\end{equation}

In a pair contraction let \(Q\) be the actual total four-momentum of
the unchanged spectators. The higher sector has
\begin{equation}
 P_{\mathrm{hi}}=Q+p+q,\qquad
 U=Q_\perp+u,\qquad x\le X_{\mathrm{hi}},\qquad t\le L_{\mathrm{hi}}.
 \label{eq:spectator}
\end{equation}
The inequalities follow from the future cone:
\((Q+p+q)^2-(p+q)^2=Q^2+2Q\cdot(p+q)\ge0\).
They refer to original matrix elements, before any auxiliary truncation
of one-particle modes.

For a finite-sector vector the exact pair expectation is
\begin{equation}
 \mathcal P(\psi)=
 \sum_{n\ge2}\sqrt{n(n-1)}
 \int\overline{\psi_{n-2}(\boldsymbol\kappa)}
 \bb_0(p,q)\psi_n(p,q,\boldsymbol\kappa)
 \,d\mu(p)d\mu(q)d\mu^{n-2}(\boldsymbol\kappa).
 \label{eq:sector}
\end{equation}
For any nonnegative function \(F\) of the total momentum, symmetry
and the hard cap \(L\le R\) give
\begin{equation}
 \sum_{n\ge2}n(n-1)\int rs\,F(P_{\mathrm{hi}})|\psi_n|^2d\mu^n
 =\left\langle F(P)\sum_{i\ne j}r_i r_j\right\rangle_\psi
 \le R^2\langle F(P)\rangle_\psi .
 \label{eq:ordered}
\end{equation}
Any branch indicator will be dropped in this nonnegative square
before applying symmetry. The factor \(n(n-1)\) is therefore controlled
without a particle-number moment.

\subsection{One common limit argument}
\label{sec:limits}
Choose real, even, nonnegative \(j\in C_c^\infty(\mathbb R^3)\) with
\(\int j=1\), and spatially convolve each differentiated field with
\(j_\epsilon(z)=\epsilon^{-3}j(z/\epsilon)\) before vacuum subtraction.
Its real multiplier \(m_\epsilon(\mathbf p)=\widehat j(\epsilon\mathbf p)\)
satisfies \(|m_\epsilon|\le1\), is rapidly decreasing for fixed
\(\epsilon>0\), and tends to one pointwise. At a sampled point the
differentiated one-particle mode, up to a unit complex phase, is
\(f_{\epsilon,\lambda,y}(p)=r m_\epsilon(\mathbf p)e^{ip\cdot(\lambda k+y)}\).
Both
\begin{equation}
 f_{\epsilon,\lambda,y},\quad r^{-1/2}f_{\epsilon,\lambda,y}
 \ \in L^2(d\mu)
 \label{eq:modes}
\end{equation}
uniformly over sampled points. At the origin this follows from
\(r\le2|\mathbf p|\) and \(d\mu\) proportional to
\(|\mathbf p|\,d|\mathbf p|\,d\Omega\); at infinity it follows from
the mollifier. The uncut mollified pair kernels are Hilbert--Schmidt,
so finite-sector contractions are ordinary integrals.

The weighted annihilator estimate and CCR imply
\begin{align}
 \|a(f)\psi\|&\le\|r^{-1/2}f\|\,\|L^{1/2}\psi\|,\nonumber\\
 \|a^\dagger(f)\psi\|^2&=\|a(f)\psi\|^2+\|f\|^2\|\psi\|^2.
 \label{eq:annihilator}
\end{align}
Thus, by polarization, the complete mollified normal-ordered form,
on either sampling set, satisfies
\begin{equation}
 |Q_\epsilon(\psi,\varphi)|
 \le C_\epsilon\|(1+L)^{1/2}\psi\|
                    \|(1+L)^{1/2}\varphi\|.
 \label{eq:graph}
\end{equation}
This controls the original number and anomalous terms together.

Let \(E_N=\mathbf1_{\{\mathsf N\le N\}}\) be the global Fock-number cutoff.
It commutes with \(L,X,T\) and all their nonnegative resource weights.
Use unnormalized \(E_N\rho E_N\). The resource expectations can only
decrease. If \(\langle L\rangle_\rho<\infty\), put
\(G=1+L\) and \(Y=G^{1/2}\rho^{1/2}\). Then \(Y\) is
Hilbert--Schmidt, \(E_NY\to Y\) in that norm, and
\begin{equation}
 \left\|G^{1/2}(\rho-E_N\rho E_N)G^{1/2}\right\|_1
 =\|YY^*-E_NYY^*E_N\|_1\longrightarrow0.
 \label{eq:weighted-trace}
\end{equation}
Equation~\eqref{eq:graph} justifies removing the number cutoff at fixed
\(\epsilon\). On a hard \(L\)-cap the same fact follows from
\(\|G^{1/2}(1-E_N)\psi\|\le\sqrt{1+R}\|(1-E_N)\psi\|\).
For the sheet's soft moment, \(\langle L\rangle\le\sqrt C\), as shown
below. No unregularized form is handled by plain trace-norm convergence.

All upper estimates below hold uniformly in \(\epsilon\) because each
pair multiplier has modulus at most one and each number form remains
positive. Once the full original state is restored, remove \(\epsilon\).
The original Hadamard two-point function minus the vacuum one is smooth,
so differentiated convolution converges uniformly on the compact
sampling neighborhoods. This identifies the limit with
\eqref{eq:line} or \eqref{eq:sheet}. Truncated states need not be Hadamard.
Mixed-state inequalities may be proved by purification with an inert
auxiliary space, or by scalar Cauchy--Schwarz in a spectral decomposition;
only the original density matrix needs the stated Hadamard property.

\section{The exact additive-gauge criterion on the line}
\label{sec:gauges}

\begin{theorem}\label{thm:gauges}
Fix \(R,C_A,C_B,m_*,t_*>0\). Let
\(A,B:[0,\infty)\to[0,\infty)\) be finite, continuous, nondecreasing,
with \(A(0)=B(0)=0\). Among the normal Hadamard states satisfying
\begin{equation}
 \rho=\ER\rho\ER,\qquad
 \Tr\rho A(X)\le C_A,\qquad \Tr\rho B(T)\le C_B,
 \label{eq:gauge-class}
\end{equation}
the infimum of \(\langle\Ql\rangle_\rho\) is finite exactly when
\begin{equation}
 \Iab:=\int_0^\infty\int_0^\infty
       \frac{dx\,dy}{1+A(x)+B(y)}<\infty .
 \label{eq:criterion}
\end{equation}
If the integral diverges, the infimum is \(-\infty\) for every
strictly positive pair of budgets. Plateaus and bounded gauges are
allowed; no differentiability, convexity, doubling, product-moment,
or statistical-independence assumption is made.
\end{theorem}

\subsection{Sufficiency: the two actual sector momenta}
Assume \(\Iab<\infty\), and write
\begin{equation}
 M_A=\int_0^\infty\frac{dx}{1+A(x)},\qquad
 M_B=\int_0^\infty\frac{dy}{1+B(y)}.
 \label{eq:marginals}
\end{equation}
Restricting the other variable to \([0,1]\) gives
\(\Iab\ge M_A/(1+B(1))\) and
\(\Iab\ge M_B/(1+A(1))\). Both marginals are finite.
Monotonicity alone also gives
\begin{equation}
 \frac{y}{1+B(y)}
 \le\int_0^y\frac{dz}{1+B(z)}\le M_B,
 \qquad y\le M_B(1+B(y)).
 \label{eq:linear}
\end{equation}
Define the finite constants
\begin{equation}
 H_R=\int_{\substack{r,s>0\\r+s\le R}}
 \frac{rs}{(r+s)^2}|\widehat h(r+s)|^2\,dr\,ds
 =\frac16\int_0^R t|\widehat h(t)|^2dt,\qquad
 D_R=4\pi^2c_\mu^2m_*^2t_*^2H_R .
 \label{eq:constants}
\end{equation}

For each exact spectator in \eqref{eq:sector}, partition the matrix
element into
\begin{equation}
 \mathcal H_>=\{|U|\ge|Q_\perp|\},\qquad
 \mathcal H_<=\{|U|<|Q_\perp|\}.
 \label{eq:branches}
\end{equation}
This is not a projection of the state. On the respective branches,
\begin{equation}
 |u|\le2|U|\quad\hbox{and}\quad |u|\le2|Q_\perp|.
 \label{eq:triangles}
\end{equation}

\paragraph{Higher-transverse branch.}
Put \(W_{\mathrm{hi}}=1+A(X_{\mathrm{hi}})+B(T_{\mathrm{hi}})\).
Future-cone monotonicity and \eqref{eq:triangles} give
\begin{equation}
 W_{\mathrm{hi}}\ge
 1+A(rs|d|^2/m_*^2)+B(|u|^2/(4t_*^2)).
 \label{eq:high-weight}
\end{equation}
The argument of \(B\) stays divided by four. Combining
\eqref{eq:reduced-measure} with
\(d^2d=\pi m_*^2dx/(rs)\) and
\(d^2u=4\pi t_*^2d\widetilde y\), where
\(\widetilde y=|u|^2/(4t_*^2)=y/4\), after angular integration
yields the conditional kernel bound
\begin{equation}
 \int_{\mathcal H_>,\,t\le R}
 \frac{|K|^2}{W_{\mathrm{hi}}}\,d\mu(p)d\mu(q)
 \le D_R\Iab .
 \label{eq:high-kernel}
\end{equation}
The right side is independent of the spectator.
Insert \(\sqrt{rsW_{\mathrm{hi}}}\) on the higher-sector vector in
\eqref{eq:sector}. Cauchy--Schwarz over sectors, spectators, and the pair,
and then \eqref{eq:ordered}, give
\begin{equation}
 |\mathcal P_>(\psi)|
 \le R\sqrt{D_R\Iab}\,\|\psi\|\,
 \langle1+A(X)+B(T)\rangle_\psi^{1/2}.
 \label{eq:high-bound}
\end{equation}
The other square sums \(\|\psi_{n-2}\|^2\) once per sector.
The factor four in \eqref{eq:high-kernel} is a measure Jacobian,
not a comparison between \(B(4y)\) and \(B(y)\).

\paragraph{Lower-transverse branch.}
Insert \(\sqrt{rs(1+A(X_{\mathrm{hi}}))}\) on the higher sector.
At fixed spectator, integrate \(d\) against the inverse \(A\)-weight
and contain the \(u\)-domain in the disk of area \(4\pi|Q_\perp|^2\).
This gives
\begin{align}
 \int_{\mathcal H_<,\,t\le R}
 \frac{|K|^2}{1+A(X_{\mathrm{hi}})}\,d\mu(p)d\mu(q)
 &\le D_R M_A T_Q\nonumber\\
 &\le D_R M_AM_B[1+B(T_Q)],
 \qquad T_Q=|Q_\perp|^2/t_*^2.
 \label{eq:low-kernel}
\end{align}
The last inequality is exactly \eqref{eq:linear}.
The two Cauchy--Schwarz squares are bounded by
\(R^2\langle1+A(X)\rangle_\psi\) and
\(D_RM_AM_B\langle1+B(T)\rangle_\psi\), respectively.
The latter is the resource of the actual lower sector, whose total
momentum is \(Q\). Therefore
\begin{equation}
 |\mathcal P_<(\psi)|
 \le R\sqrt{D_RM_AM_B}\,
 \langle1+A(X)\rangle_\psi^{1/2}
 \langle1+B(T)\rangle_\psi^{1/2}.
 \label{eq:low-bound}
\end{equation}
This product of scalar expectations is not an expectation of a product.

Retain the original nonnegative number form \eqref{eq:number-gram}.
For a normalized density matrix the bounds imply
\begin{equation}
 \boxed{\displaystyle
 \langle\Ql\rangle_\rho\ge
 -2R\sqrt{D_R}\left[
 \sqrt{\Iab(1+C_A+C_B)}
 +\sqrt{M_AM_B(1+C_A)(1+C_B)}
 \right].}
 \label{eq:gauge-bound}
\end{equation}
For mixed states the scalar Cauchy--Schwarz inequality sums the two
expectation factors, or one uses auxiliary-valued wavefunctions in a
purification. At fixed mollifier the argument applies first to global
finite-number truncations. Section~\ref{sec:limits} removes them and then
the mollifier with no additional resource premise. This proves
sufficiency on the true line. The displayed constant is not optimized.

\subsection{Necessity: smooth states with the original budgets}
\label{sec:necessity}
Suppose \(\Iab=\infty\). Since \(\widehat h(0)=\int h>0\), choose a
fixed band \(I_0=(r_0,r_1)\Subset(0,\infty)\) such that
\begin{equation}
 2r_1<R,\qquad
 \inf_{r,s\in I_0}|\widehat h(r+s)|>0.
 \label{eq:band}
\end{equation}
On this band the true two-particle cost is
\begin{equation}
 W(p,q)=1+A(x)+B(y).
 \label{eq:true-W}
\end{equation}
Choose a nonzero \(\vartheta\in C_c^\infty(I_0)\),
\(0\le\vartheta\le1\), and symmetric compact cutoffs
\begin{equation}
 \chi_n(p,q)=\vartheta(r)\vartheta(s)\alpha_n(x)\beta_n(y),
 \qquad 0\le\chi_n\le1.
 \label{eq:cutoff}
\end{equation}
The invariance of \(x,y\) under particle exchange ensures symmetry.
Bounded \(x,y\), together with \(r,s\in I_0\), imply compact physical
momentum support by \eqref{eq:jac}.

\paragraph{Exhausting the divergent integral.}
There are three exhaustive cases, with \(M_A,M_B\) defined by
\eqref{eq:marginals}.
\begin{enumerate}
\item If \(M_A=\infty\), fix a nonzero smooth \(y\)-cutoff in
 \(0<y_0<y<y_1<\infty\) and exhaust the \(x\)-tail.
 On this support
 \(W\le(1+B(y_1))(1+A(x))\).
 This case also covers simultaneous divergence of both marginals.
\item If \(M_A<\infty\) and \(M_B=\infty\), fix a nonzero smooth
 \(x\)-cutoff in \(0<x_0<x<x_1<\infty\) and exhaust the \(y\)-tail.
 Here \(W\le(1+A(x_1))(1+B(y))\).
\item If both marginals are finite, the strips \(x\le1\) and
 \(y\le1\) have finite integrals, bounded by \(M_B\) and \(M_A\).
 Hence the quadrant \(x,y\ge1\) still has infinite integral; exhaust
 that quadrant.
\end{enumerate}
Use smooth cutoffs equal to one on expanding inner compact sets.
Equation~\eqref{eq:raw-angular}, whose longitudinal coefficient is
positive on a fixed smaller band, proves in every case that
\begin{equation}
 J_n^2=\int\frac{\chi_n^2|\bb|^2}{W}\,d\mu(p)d\mu(q)
 \longrightarrow\infty .
 \label{eq:J}
\end{equation}
This uses the raw functional \(\bb\), not the reduced \(K\).

\paragraph{Continuous gauges and exact normalization.}
The formal reciprocal \(W^{-1}\) need not be smooth. On a compact
neighborhood of \(\supp\chi_n\), it is continuous, positive, and bounded
away from zero. Smooth uniform approximation, followed by averaging
under particle exchange, supplies a real symmetric smooth \(q_n\) with
\begin{equation}
 \frac{3}{4W}\le q_n\le\frac{5}{4W}
 \quad\hbox{on }\supp\chi_n .
 \label{eq:smoothing}
\end{equation}
The approximation is local to each compact support; there is no global
growth comparison or smoothing of the resource operator.
Define
\begin{equation}
 Z_n^2=\int W\chi_n^2|\bb|^2q_n^2\,d\mu(p)d\mu(q),
 \qquad
 f_n=-\frac{\chi_n\overline{\bb}\,q_n}{Z_n}.
 \label{eq:fn}
\end{equation}
These are genuine symmetric smooth compact two-particle wavefunctions,
and, with the original continuous \(W\),
\begin{equation}
 \int W|f_n|^2d\mu^2=1,\qquad
 \frac34J_n\le Z_n\le\frac54J_n,\qquad
 -\ell(f_n)\ge\frac35J_n .
 \label{eq:dual}
\end{equation}
For the last inequality the uncut observable contains
\(\int\chi_n|\bb|^2q_n\), whereas the norm contains \(\chi_n^2\).
The inequality \(\chi_n\ge\chi_n^2\) is the required comparison.
The phase \(-\overline{\bb}\) makes \(\ell(f_n)\) real and negative even
when \(\widehat h\) is complex.

\subsection{The original positive number term of the counterexamples}
\label{sec:number-counter}
For a symmetric two-particle wavefunction \(f\), the exact number form is
\begin{equation}
 N_h(f):=\langle f,d\Gamma(A_h)f\rangle
 =4\int h(\lambda)\,d\lambda\int d\mu(q)
 \left|\int r e^{-ir\lambda}f(p,q)\,d\mu(p)\right|^2 .
 \label{eq:two-number}
\end{equation}
Thus the genuine difference-frequency kernel has not been replaced.
Fix the actual spectator \(q=(s,w)\), \(s\in I_0\), and let \(S_q\)
be the active \(p\)-support. Weighted Cauchy--Schwarz gives
\begin{align}
 \left|\int r e^{-ir\lambda}f(p,q)\,d\mu(p)\right|^2
 &\le D(q)\int W(p,q)|f(p,q)|^2\,d\mu(p),\nonumber\\
 D(q)&=\int_{S_q}\frac{r^2}{W(p,q)}\,d\mu(p)
 =c_\mu\int_{I_0}r\,dr
   \int_{\mathrm{active}\ v}\frac{d^2v}{W(p,q)}.
 \label{eq:Dq}
\end{align}
All three exhaustion cases give a bound \(D(q)\le D_*<\infty\)
independent of \(n,s,w\):
\begin{itemize}
\item If \(M_A<\infty\), translate \(v\) by \((r/s)w\) to obtain
 \(\int d^2v/(1+A(x))=\pi m_*^2(r/s)M_A\).
 Hence \(D_*\) can be
 \(c_\mu\pi m_*^2M_A r_0^{-1}\int_{I_0}r^2dr\).
\item In the first exhaustion case, the fixed \(y\)-annulus restricts
 \(v\) to \(|v+w|\le t_*\sqrt{y_1}\).
 Since \(W\ge1\), one can take
 \(D_*=c_\mu\pi t_*^2y_1\int_{I_0}r\,dr\).
\item In the second exhaustion case, the fixed \(x\)-annulus restricts
 \(|v-(r/s)w|^2\le m_*^2x_1r/s\).
 One can therefore instead take
 \(D_*=c_\mu\pi m_*^2x_1r_0^{-1}\int_{I_0}r^2dr\).
\end{itemize}
The disk centers may move arbitrarily far with \(w\); their areas
remain bounded. These estimates cover the case in which both marginal
inverse integrals diverge. Local reciprocal smoothing changes no
support. Equations~\eqref{eq:dual}--\eqref{eq:Dq} imply
\begin{equation}
 0\le N_h(f_n)\le4\|h\|_1D_*=:C_{\mathrm{num}}.
 \label{eq:number-uniform}
\end{equation}

Choose one fixed
\(0<\lambda\le\min\{1,\sqrt{C_A},\sqrt{C_B}\}\) and set
\begin{equation}
 \Psi_n=\frac{\Om+\lambda f_n}
 {\sqrt{1+\lambda^2\|f_n\|^2}}.
 \label{eq:normalized}
\end{equation}
Because \(W\ge1,A(x),B(y)\), the norm and the two unnormalized
resource costs of \(f_n\) are at most one.
The vacuum has zero resource cost, and the resource operators preserve
particle number. Thus \(\langle A(X)\rangle_{\Psi_n}\le\lambda^2\le C_A\)
and \(\langle B(T)\rangle_{\Psi_n}\le\lambda^2\le C_B\).
The actual two-particle total \(L=r+s<2r_1<R\), so the hard cap is
also exact. Finally
\begin{align}
 \langle\Ql\rangle_{\Psi_n}
 &=\frac{2\lambda\operatorname{Re}\ell(f_n)
          +\lambda^2N_h(f_n)}
         {1+\lambda^2\|f_n\|^2}\nonumber\\
 &\le-\frac{6\lambda}{5(1+\lambda^2)}J_n
          +\lambda^2C_{\mathrm{num}}\longrightarrow-\infty .
 \label{eq:failure}
\end{align}
Each finite \(n\) state is Fock-normal and Hadamard: compact smooth
mass-shell wavefunctions make its two-point difference from the vacuum
smooth, with all spacetime derivatives taken under compact integrals.
No limiting state is needed. This completes the necessity proof of
Theorem~\ref{thm:gauges}, including control of the positive number term.

\section{Inverse gauges and the critical logarithmic tradeoff}
\label{sec:logs}

Define extended sublevel lengths
\begin{equation}
 F_A(s)=\Leb\{x\ge0:A(x)\le s\},\qquad
 F_B(s)=\Leb\{y\ge0:B(y)\le s\}
 \label{eq:sublevel}
\end{equation}
and the sublevel area \(V(s)=\Leb_2\{A(x)+B(y)\le s\}\).
For \(s>0\) continuity at zero makes both lengths positive, although
either may be infinite. At \(s=0\), products are interpreted as
rectangle measures, without affecting the integral.
Tonelli's theorem and the two containing rectangles give
\begin{align}
 \Iab&=\int_0^\infty\frac{V(s)}{(1+s)^2}\,ds,\nonumber\\
 F_A(s/2)F_B(s/2)&\le V(s)\le F_A(s)F_B(s).
 \label{eq:rectangles}
\end{align}
Indeed \(1/(1+w)=\int_w^\infty(1+s)^{-2}ds\).
If
\(\mathcal J=\int_0^\infty F_A(s)F_B(s)(1+s)^{-2}ds\),
substitution \(s=2t\) in the lower bound yields
\begin{equation}
 \frac12\mathcal J\le\Iab\le\mathcal J ,
 \label{eq:inverse}
\end{equation}
because \(2/(1+2t)^2\ge1/[2(1+t)^2]\).
This exact integrability test includes plateaus and bounded gauges.
It does not compare \(F_A(2s)\) with \(F_A(s)\).

\begin{corollary}\label{cor:logs}
Assume, only for this corollary, that at infinity
\begin{equation}
 A(x)\sim c_Ax^a(\log x)^\alpha,\qquad
 B(y)\sim c_By^b(\log y)^\beta ,
 \quad c_A,c_B,a,b>0,\quad \alpha,\beta\in\mathbb R.
 \label{eq:powerlog}
\end{equation}
With continuous nondecreasing zero-at-zero extensions near the origin,
the null-line class \eqref{eq:gauge-class} has a uniform lower bound
if and only if
\begin{equation}
 \frac1a+\frac1b<1
 \quad\hbox{or}\quad
 \left(\frac1a+\frac1b=1\ \hbox{and}\
       \frac{\alpha}{a}+\frac{\beta}{b}>1\right).
 \label{eq:log-frontier}
\end{equation}
\end{corollary}
\begin{proof}
Substitution in the asymptotic inverse, followed by the monotone
squeeze, gives
\[
 F_A(s)\sim
 (a^\alpha/c_A)^{1/a}s^{1/a}(\log s)^{-\alpha/a},
\]
and likewise for \(F_B\). Thus \eqref{eq:inverse} reduces the tail
test to
\[
 \int^\infty s^{\kappa-2}(\log s)^{-\theta}ds,\qquad
 \kappa=1/a+1/b,\quad\theta=\alpha/a+\beta/b.
\]
Its convergence is precisely \eqref{eq:log-frontier}, and
Theorem~\ref{thm:gauges} supplies both state-space directions.
\end{proof}

Pure powers therefore require the strict inequality \(1/a+1/b<1\).
At the critical power equality, the logarithmic equality
\(\theta=1\) is still on the unbounded side: the inverse-gauge test
diverges as \(\log\log S\) at its upper level cutoff \(S\).
For \(\theta<1\) this test diverges as
\((\log S)^{1-\theta}\).
These are integral-exhaustion rates; no optimal rate for the negative
energy is asserted. The normalized vacuum interference has magnitude at
least a fixed multiple of the square root of a divergent squared dual norm.
For example, \(a=b=2\) is bounded exactly when
\(\alpha+\beta>2\); \(\alpha=\beta=1\) still fails.

\section{A literal hard invariant-mass cap}
\label{sec:hard-line}

A hard cap is not a finite continuous gauge. The following result has
a direct proof; no infinite-penalty limit is taken.

\begin{proposition}\label{prop:hard-line}
Fix \(R,\Xi,C_T>0\) and \(p>0\). On the true null line, impose actual
joint total-spectrum support \(L\le R,\ X\le\Xi\) and the separate
moment \(\langle T^{p/2}\rangle\le C_T\).
The lower envelope is finite if and only if \(p>2\).
\end{proposition}
\begin{proof}
Write \(q=p/2\). Future-cone monotonicity in the original sector matrix
element gives \(t\le R,\ x\le\Xi\).
Integrating the capped relative disk in \eqref{eq:reduced-measure} leaves
\[
 \pi c_\mu^2m_*^2\Xi
 \frac{rs}{t^2}|\widehat h(t)|^2\,dr\,ds\,d^2u .
\]
For \(q>1\), let \(M_q=\int_0^\infty(1+y^q)^{-1}dy<\infty\).
On the high branch \eqref{eq:branches}, use the actual weight
\(1+T_{\mathrm{hi}}^q\ge1+(|u|^2/(4t_*^2))^q\).
Its conditional squared kernel integral is at most
\(D_R\Xi M_q\). The ordered-pair square is bounded by
\(R^2\langle1+T^q\rangle\).
On the low branch, integrate over
\(|u|\le2|Q_\perp|\); the conditional squared kernel is at most
\(D_R\Xi T_Q\), and the other square is at most \(R^2\).
For a normalized state, Lyapunov's inequality gives
\(\langle T\rangle\le C_T^{1/q}\).
Keeping the number form positive, one obtains
\begin{equation}
 \langle\Ql\rangle\ge
 -2R\sqrt{D_R\Xi}
 \left[\sqrt{M_q(1+C_T)}+C_T^{1/(2q)}\right],
 \qquad q>1 .
 \label{eq:hard-bound}
\end{equation}
Section~\ref{sec:limits} applies, since both caps are preserved by
global number truncation.

For \(0<q\le1\), retain the longitudinal band \eqref{eq:band}, fix a
nonzero smooth \(x\)-cutoff in
\(0<x_0<x<x_1<\Xi\), and exhaust \(y\ge1\) by smooth cutoffs.
Use the raw functional \(\bb\) and \(W_q=1+y^q\).
Equation~\eqref{eq:raw-angular} gives
\begin{equation}
 J_S^2=\int\frac{\chi_S^2|\bb|^2}{W_q}d\mu^2
 \asymp\int_1^S\frac{dy}{1+y^q}\longrightarrow\infty .
 \label{eq:hard-dual}
\end{equation}
Take \(f_S=-\chi_S\overline{\bb}/(W_qJ_S)\), which is smooth
on this annular support. Its exact \(W_q\)-cost is one, its norm and
\(T^q\)-cost are at most one, and \(\ell(f_S)\le-J_S\).
At fixed spectator the active disk satisfies
\[
 |v-(r/s)w|^2\le m_*^2x_1r/s .
\]
Equations~\eqref{eq:two-number}--\eqref{eq:Dq} with \(W_q\ge1\)
give the uniform bound
\[
 N_h(f_S)\le
 4\|h\|_1c_\mu\pi m_*^2x_1r_0^{-1}\int_{I_0}r^2dr .
\]
The normalized states \eqref{eq:normalized} with
\(0<\lambda\le\min(1,\sqrt{C_T})\) obey both strict caps and the
moment budget, while their sampled energy tends to \(-\infty\).
They are smooth finite-particle Hadamard states.
At \(p=2\), \(J_S^2\asymp\log S\) and the negative interference has
order \(-\sqrt{\log S}\). This proves the endpoint as well as the
subcritical range directly.
\end{proof}

\section{A separate obstruction at one exact joint law}
\label{sec:law}

\begin{theorem}\label{thm:law}
For every \(R,\Xi>0\), there exist a probability law \(\mu\) for
\((L,X)\), fixed positive vacuum and two-particle weights, and normalized
vacuum--two-particle Hadamard vectors \(\Psi_N\) such that every
\(\Psi_N\) has exactly that law and those weights, its two-particle
spectral support lies strictly inside \(0<L<R,\ 0\le X<\Xi\), and
\(\langle\Ql\rangle_{\Psi_N}\to-\infty\).
\end{theorem}
\begin{proof}
Use \(z=v/r\), so
\begin{equation}
 p^0=\frac r2(1+|z|^2),\qquad
 p^3=\frac r2(|z|^2-1),\qquad
 d\mu(p)=c_\mu r\,dr\,d^2z.
 \label{eq:z-coords}
\end{equation}
For \(\mathbf a\in\mathbb R^2\) consider, on arbitrary four-momenta,
\begin{equation}
 r'=r,\qquad v'=v+\mathbf a r,\qquad
 \ell'=\ell+2\mathbf a\cdot v+|\mathbf a|^2r,
 \quad \ell=p^0+p^3 .
 \label{eq:nullrotation}
\end{equation}
This linear map preserves \(r\ell-|v|^2\), has determinant one,
and is connected to the identity. It is therefore a proper
orthochronous Lorentz transformation. It fixes \(k\) and every point
\(\lambda k\). On the mass shell it acts as \(z\mapsto z+\mathbf a\).
The scalar Fock representation \(U(\mathbf a)\) preserves the measure,
fixes \(\Om\), commutes with particle number, and by covariance obeys
\begin{equation}
 U(\mathbf a)\Ql U(\mathbf a)^*=\Ql
 \label{eq:invariance}
\end{equation}
as a quadratic-form identity on the smooth finite-particle domain.
For two particles with coordinates \((r,z),(s,z')\),
\begin{equation}
 L_2=r+s,\qquad X_2=\frac{rs|z-z'|^2}{m_*^2}.
 \label{eq:law-pair}
\end{equation}
Both are preserved by a common null rotation.

Choose a compact positive longitudinal band close enough to zero that
\(\widehat h(r+s)\ne0\) and \(r+s<R\). Choose a small compact disk
\(Z\subset\mathbb R^2\) so that
\(rs|z-z'|^2/m_*^2<\Xi\) throughout the support.
A smooth symmetric seed \(\zeta\), supported inside this product
region, can be normalized to \(\|\zeta\|=1\) and phased so that
\[
 b=\langle\Om,\Ql\zeta\rangle<0
\]
is real; the raw pair functional is nonzero there.
Select \(\mathbf a_j\) so that the disks \(Z+\mathbf a_j\) are
pairwise disjoint, and put \(\zeta_j=U(\mathbf a_j)\zeta\).
The \(\zeta_j\) are orthonormal and have the same vacuum matrix
element \(b\).

For any bounded Borel \(F\), its two-particle action is multiplication
by \(F(r+s,rs|z-z'|^2/m_*^2)\).
The common rotation leaves this multiplier invariant, and disjoint
support kills cross matrix elements. Hence
\[
 \langle\zeta_i,F(L,X)\zeta_j\rangle
 =\delta_{ij}\langle\zeta,F(L,X)\zeta\rangle .
\]
With fixed \(c>0\), define
\begin{equation}
 \Psi_N=\frac{\displaystyle\Om+
          \frac c{\sqrt N}\sum_{j=1}^N\zeta_j}{\sqrt{1+c^2}}.
 \label{eq:law-state}
\end{equation}
It follows exactly, for every bounded Borel \(F\), that
\begin{equation}
 \langle F(L,X)\rangle_{\Psi_N}
 =\frac{F(0,0)+c^2\langle\zeta,F(L,X)\zeta\rangle}{1+c^2}.
 \label{eq:law-exact}
\end{equation}
Thus the full joint law and the sector weights \(1/(1+c^2)\) and
\(c^2/(1+c^2)\) are independent of \(N\).

The original number kernel need not be diagonal or factorized.
In \(\langle\zeta_i,(A_h\otimes I)\zeta_j\rangle\), the unchanged
spectator would have to lie in both disjoint disks
\(Z+\mathbf a_i\) and \(Z+\mathbf a_j\); this is impossible for
\(i\ne j\). The same holds for \(I\otimes A_h\).
All off-diagonal number terms therefore vanish exactly. The diagonal
number expectation is the same finite \(n_0\ge0\) for every packet,
by \eqref{eq:invariance} and particle-number preservation. Consequently
\begin{equation}
 \langle\Ql\rangle_{\Psi_N}
 =\frac{2c\sqrt N\,b+c^2n_0}{1+c^2}\longrightarrow-\infty .
 \label{eq:law-energy}
\end{equation}
For each finite \(N\), all rotated physical momentum supports are
compact and smooth, so the state is Hadamard.
The construction needs no limiting vector.
\end{proof}

One common null rotation by itself leaves the expectation unchanged.
The divergence in \eqref{eq:law-energy} comes from coherent addition
of distinct orthogonal packets and their common vacuum coupling.
Theorem~\ref{thm:law} is existential in the common law and imposes no
budget on \(T\). The gauge theorem, by contrast, imposes a transverse
budget but fixes no joint law. Neither theorem substitutes for the other.

\section{The sharp soft moment on a fixed transverse sheet}
\label{sec:sheet}

Now use \eqref{eq:sheet}, with its fixed nonzero transverse sampler.
There is no hard cap on \(L\), \(X\), or particle number in this section.

\begin{theorem}\label{thm:sheet}
For every \(C>0\) and \(\nu\ge0\), impose only
\begin{equation}
 \mathcal M_\nu(\rho)=\Tr\rho L^2(1+X)^\nu\le C.
 \label{eq:sheet-budget}
\end{equation}
Over the normal Hadamard class the lower envelope of
\(\langle\Qs\rangle\) is finite if and only if \(\nu>1\).
\end{theorem}

\subsection{The actual sheet kernels and all-sector bound}
Define \(\widehat\eta(u)=\int\eta(y)e^{-iu\cdot y}d^2y\).
The conventions in \eqref{eq:field} and the embedding
\(\lambda k+y\) give the exact kernels
\begin{align}
 \bb_{0,\eta}(p,q)
 &=-rs\,\widehat h(r+s)\widehat\eta(-(v+w)),\nonumber\\
 A_{h,\eta}(p,q)
 &=2rs\,\widehat h(s-r)\widehat\eta(v-w),\qquad
 \bb_\eta=\sqrt2\,\bb_{0,\eta}.
 \label{eq:sheet-kernels}
\end{align}
The number form is the integral of the original squared annihilation
amplitude against \(2h(\lambda)\eta(y)\ge0\).
In particular it is positive. The sum in the pair channel and the
difference in the number channel cannot be interchanged.

For \(\nu>1\), put
\begin{equation}
 K_\nu(p,q)=\frac{\bb_{0,\eta}(p,q)}
                  {\sqrt{rs}(1+x)^{\nu/2}}.
 \label{eq:sheet-K}
\end{equation}
The exact relative integral and norm are
\begin{align}
 \int_{\mathbb R^2}
 \frac{d^2d}{(1+rs|d|^2/m_*^2)^\nu}
 &=\frac{\pi m_*^2}{(\nu-1)rs},\nonumber\\
 \mathcal H_\nu^2:=\|K_\nu\|_2^2
 &=\frac{c_\mu^2\pi m_*^2}{6(\nu-1)}
 \|\widehat\eta\|_2^2
 \int_0^\infty t|\widehat h(t)|^2dt<\infty .
 \label{eq:sheet-HS}
\end{align}
Boundedness of \(\widehat h\) controls zero and its Schwartz decay
controls infinity. There is no hidden longitudinal or transverse cap.

On an \(n\)-particle configuration,
\(x_{ij}=(p_i+p_j)^2/m_*^2\le X_n\) by the future cone. Thus
\begin{equation}
 \sum_{i\ne j}r_i r_j(1+x_{ij})^\nu
 \le L_n^2(1+X_n)^\nu .
 \label{eq:sheet-ordered}
\end{equation}
Let \(\mathcal C_\eta\) be the annihilation-pair term.
At each fixed spectator, Cauchy--Schwarz with \(K_\nu\) yields
\begin{align}
 \|\mathcal C_\eta\psi_n\|^2
 &\le \mathcal H_\nu^2 n(n-1)
       \int rs(1+x)^\nu|\psi_n|^2d\mu^n\nonumber\\
 &\le\mathcal H_\nu^2
       \langle\psi_n,L^2(1+X)^\nu\psi_n\rangle .
 \label{eq:sheet-sector}
\end{align}
The outputs from different input sectors are orthogonal.
Summing and using the original positive number term proves, for
normalized vectors and then density matrices,
\begin{equation}
 \langle\Qs\rangle_\rho
 \ge-2\mathcal H_\nu\sqrt{\mathcal M_\nu(\rho)}
 \ge-2\mathcal H_\nu\sqrt C .
 \label{eq:sheet-bound}
\end{equation}
This controls all Fock sectors with the actual total moment.
Since \(\mathcal M_\nu\ge\langle L^2\rangle\),
\(\langle L\rangle\le\sqrt C\).
The weighted trace convergence \eqref{eq:weighted-trace} therefore
removes the global number cutoff at each fixed mollifier.
Finally Section~\ref{sec:limits} identifies the true sheet expectation.

\subsection{The endpoint and the original difference-frequency Schur bound}
For \(0\le\nu\le1\), select a compact positive band \(r,s\in I_0\)
on which \(\widehat h(r+s)\ne0\), and a small compact neighborhood of
\(u=0\) on which \(\widehat\eta(-u)\ne0\).
This is possible because both samplers have positive integral.
Take one combined smooth symmetric cutoff
\(0\le\chi_D(p,q)\le1\), including these fixed factors and a radial
\(d\)-cutoff supported in \(1\le|d|\le D\), equal to one on a growing
inner annulus and a smaller fixed \(r,s,u\) patch. Set
\begin{equation}
 W_2=t^2(1+x)^\nu,\qquad
 J_D^2=\int\frac{\chi_D^2|\bb_\eta|^2}{W_2}d\mu^2,\qquad
 f_D=-\frac{\chi_D\overline{\bb_\eta}}{W_2J_D}.
 \label{eq:sheet-lower-state}
\end{equation}
The actual two-particle moment cost is exactly one,
\(\int W_2|f_D|^2d\mu^2=1\), and
\(\ell_\eta(f_D)\le-J_D\) by \(\chi_D\ge\chi_D^2\).
The fixed radial and \(u\) supports, the Jacobian, and the raw measure
give
\begin{equation}
 J_D^2\asymp\int_1^D
          \frac{\varrho\,d\varrho}{(1+c_0\varrho^2)^\nu}
 \asymp
 \begin{cases}
 D^{2-2\nu},&0\le\nu<1,\\
 \log D,&\nu=1 .
 \end{cases}
 \label{eq:sheet-dual-growth}
\end{equation}
If \(I_0=(r_0,r_1)\), the simple lower bound \(W_2\ge(2r_0)^2\)
also gives \(\|f_D\|^2\le c_f:=(2r_0)^{-2}\), uniformly in \(D\).

The original number kernel in \eqref{eq:sheet-kernels}, compressed
only for this estimate to the fixed radial band, obeys both Schur
bounds
\begin{equation}
 \sup_{p:\,r\in I_0}
 \int_{s\in I_0}|A_{h,\eta}(p,q)|\,d\mu(q)
 \le S_{I_0}:=
 2c_\mu r_1|I_0|
 \sup_{I_0-I_0}|\widehat h|\,\|\widehat\eta\|_1 .
 \label{eq:schur}
\end{equation}
The column bound is identical by Hermiticity.
The cancellation of \(s\) against \(d\mu(q)=c_\mu ds\,d^2w/s\)
and integration of \(|\widehat\eta(v-w)|\) justify this bound.
There is no transverse support dependence.
Therefore
\[
 0\le\langle f_D,d\Gamma(A_{h,\eta})f_D\rangle
 \le2S_{I_0}\|f_D\|^2\le2S_{I_0}c_f .
\]
For fixed \(0<\lambda\) with \(\lambda^2\le C\), the states
\[
 \Psi_D=\frac{\Om+\lambda f_D}{\sqrt{1+\lambda^2\|f_D\|^2}}
\]
have \(\mathcal M_\nu(\Psi_D)\le\lambda^2\le C\), and
\begin{equation}
 \langle\Qs\rangle_{\Psi_D}
 \le-\frac{2\lambda}{1+\lambda^2c_f}J_D
          +2\lambda^2S_{I_0}c_f\longrightarrow-\infty .
 \label{eq:sheet-failure}
\end{equation}
Each is smooth with compact physical momentum support and is Hadamard.
At the endpoint the squared dual norm is logarithmic and the negative
interference grows on the square-root logarithmic scale.
This proves Theorem~\ref{thm:sheet}.

\begin{corollary}\label{cor:hard-sheet}
For the fixed sheet, actual joint support \(L\le R,\ X\le\Xi\) gives
a finite lower bound without a transverse-momentum budget.
\end{corollary}
\begin{proof}
For any fixed \(\nu>1\),
\(\mathcal M_\nu\le R^2(1+\Xi)^\nu\). Apply
\eqref{eq:sheet-bound} to obtain
\(\langle\Qs\rangle\ge-2\mathcal H_\nu R(1+\Xi)^{\nu/2}\).
\end{proof}
This is a corollary for a different sampler, not a hard-gauge limit
of Theorem~\ref{thm:gauges}.

\section{Primary comparisons, cutoff quantifiers, and scope}
\label{sec:literature}

Fewster and Roman prove the unrestricted null-line obstruction for this
free scalar field \cite{FR}; their erratum preserves that conclusion
\cite{FRerr}. The unboundedness mechanism without the present resource
constraints is therefore prior work. Fliss and Freivogel analyze
transverse light-sheet smearing and squeezed states with compensating
transverse momenta in Sections~2.1--2.2 of \cite{FF}.
The double-null bounds of \cite{DSNEC} add a second null averaging
direction. Neither this mechanism nor the change of sampler is claimed
as new here. Our proofs concern the specific total-resource classes
in Table~\ref{tab:classes}.

Freivogel, Kontou, and Krommydas \cite[Sec.~2.3]{FKK} apply an
individual transverse cutoff in Eqs.~(22)--(28) and describe a
pair center-of-mass cutoff in Eqs.~(29)--(31), testing the
Fewster--Roman one-parameter family. That section also states that
a proof of SNEC with its coefficients remains to be supplied there.
In the normalization of their Eq.~(29),
\begin{equation}
 E_{\mathrm{cm,FKK}}^2=p\cdot q,\qquad
 (p+q)^2=2p\cdot q .
 \label{eq:fkk}
\end{equation}
We do not treat that pair invariant as new, nor identify the separate
global budgets with an individual-mode UV regulator.

The following distinctions follow directly from our construction.
On a \emph{simultaneously occupied two-particle configuration}, a
pair-invariant cap is the total \(P^2\) cap, up to the factor in
\eqref{eq:fkk}. But a condition on \emph{every pair of modes in the
union of one-particle supports} is stronger. For momenta drawn from
two different orbit packets,
\begin{equation}
 2p_i\cdot q_j=rs\,|z-z'+\mathbf a_i-\mathbf a_j|^2 .
 \label{eq:cross-support}
\end{equation}
This can grow without bound. Those cross-packet configurations have
zero two-particle wavefunction amplitude in \eqref{eq:law-state};
they are nevertheless included in the stronger support-union rule.
Thus Theorem~\ref{thm:law} satisfies a total spectral cap and the
configuration-wise pair cap, but is not a counterexample to a regulator
that additionally imposes the support-union rule. It also eventually
violates an individual transverse cutoff, since
\(v\mapsto v+\mathbf a r\) in the fixed transverse frame.
The family called a boost in the cited calculation is not identified
with our common null-rotation orbit or its coherent superposition.

For general particle number,
\(P^2=2\sum_{i<j}p_i\cdot p_j\).
A total invariant cap bounds every occupied pair by future-cone
positivity, while pair caps alone need not bound this sum uniformly as
particle number grows. The statement of a cutoff must therefore specify
its configurations, supports, and particle-number quantifiers.
The exact-law proof uses these quantifiers as stated, and the
additive-gauge proof retains the spectator in every sector.

The mathematical conclusions are restricted to the stated free,
massless, minimally coupled scalar, fixed samplers, and normal
Hadamard state classes in four-dimensional Minkowski spacetime.
A companion paper imposes total laboratory energy moments instead. Its state classes differ from the momentum constraints here. There is no laboratory-energy threshold or beam-width scaling theorem
in this article. No optimal constants, interacting-QFT extension,
curved-space result, or general priority claim is made.
The literature check is targeted. Compact affine sampling is not
complete ANEC, and neither these results nor an exchange of sampling
limits here proves or disproves ANEC. The total-resource statements
also do not assert the validity or failure of SNEC as a
semiclassical-gravity condition.

\section*{Reproducibility}
The proofs are analytic and require no numerical data.
The accompanying supplementary archive includes an exact symbolic check of
the Lorentz transformation, pair invariant, Jacobian, radial factor,
and raw/reduced measure coefficients. Those checks audit algebra only;
the sector inequalities, conditional number bounds, and limit
arguments are proved in the text.

\section*{Declarations}
\noindent Funding. No external funding was received.\\
Conflicts of interest. The author declares no conflicts of interest.\\
Data availability. All arguments are analytical. No datasets were generated.\\
AI assistance. The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}